\def\ptitle{A counterexample to the Rivest\textendash Vuillemin conjecture on monotone Boolean functions}
\def\running{A counterexample to the Rivest--Vuillemin conjecture}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{xcolor,booktabs,fancyhdr,enumitem}
\definecolor{ink}{HTML}{142F40}
\definecolor{teal}{HTML}{006861}
\definecolor{muted}{HTML}{526571}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdfauthor={Adam Henriksson},pdftitle={\ptitle}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\sffamily\color{muted}\thepage}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=1.65em}
\newcommand{\opening}[1]{\thispagestyle{first}
\noindent{\sffamily\footnotesize\color{teal}Preprint\hfill Revised 25 December 2026}\par
\vspace{2pt}{\color{teal}\hrule height .85pt}
\vspace{19pt}
{\noindent\LARGE\bfseries\color{ink}#1\par}\vspace{10pt}
{\noindent\large Adam Henriksson\par}\vspace{13pt}}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{0pt}\setlength{\rightmargin}{.8em}}\item[]\small\textbf{\color{teal}Abstract.}\enspace}{\end{list}}
\newcommand{\AG}{\operatorname{Aut}}

\begin{document}
\opening{A counterexample to the Rivest--Vuillemin\\[2pt] conjecture on monotone Boolean functions}
\begin{abstract}
A Boolean function on $m$ variables is evasive if every decision tree computing it must read all $m$ variables on some input. The monotone Rivest--Vuillemin conjecture asserts that every nonconstant monotone Boolean function whose symmetry group acts transitively on the variables is evasive. We construct a counterexample. An ordering of the elementary collapses of a vertex-transitive simplicial complex determines a decision tree that leaves at least one variable unread on every input. Iteration gives a family of functions on $n=m^j$ variables with decision-tree depth at most $n^{1-\varepsilon}$ for a fixed $\varepsilon>0$, disproving the weak evasiveness conjecture as well. The construction does not resolve the graph-property case. The computer-assisted proof has been verified in Lean~4. The results have not been independently reviewed.
\end{abstract}

\sect{Introduction}

A decision tree computes a Boolean function by reading its input bits one at a time, where the choice of the next bit may depend on the answers so far. For a Boolean function $f$ on $m$ bits let $D(f)$ be the number of bits that the best deterministic decision tree for $f$ reads in the worst case. Reading all the bits gives $D(f)\le m$. The function is called \emph{evasive} if $D(f)=m$. It is called \emph{weakly symmetric} if some group of permutations of the $m$ coordinates preserves $f$ and acts transitively on the coordinates.

The study of evasive functions started with graph properties, where the coordinates are the possible edges of a graph and the symmetries come from renaming the vertices. The Aanderaa--Karp--Rosenberg conjecture, which grew out of a problem stated by Rosenberg \cite{Ros}, says that every nontrivial monotone graph property is evasive. See the lecture notes of Lov\'asz and Young \cite{LY}. Rivest and Vuillemin \cite{RV} considered weakly symmetric functions in general. They conjectured that such a function is evasive if it takes different values at the empty and the full input, and they proved this when $m$ is a prime power. Illies \cite{Ill} found a counterexample on twelve coordinates, but his function is not monotone. This left the conjecture that every nonconstant monotone weakly symmetric function is evasive, which is also called the Rivest--Vuillemin conjecture. It contains the conjecture for graph properties as a special case. Gao and coauthors proved it for functions of six \cite{GHW}, ten \cite{GWDH} and twelve \cite{GDHJ} variables, and Tong, Wu and Du \cite{TWD} for fourteen variables. Together with the prime-power case and the trivial case $m=1$, these results cover all $m\le14$. Further partial results are due to Lutz \cite{Lu1}, and Bj\"orner, Matou\v{s}ek and Ziegler \cite{BMZ} give a survey. Adiprasito, Benedetti and Menara have also announced a counterexample \cite{ABM,Be}. The proof below is independent of their announced result.

\begin{thm}\label{main}
There exist an integer $m>1$ and a nonconstant monotone increasing Boolean function $f$ on $m$ coordinates with transitive symmetry and $D(f)\le m-1$. For this $m$ there is a constant $\varepsilon>0$ such that for each integer $j\ge1$ there is a function $f_n$ of the same kind on $n=m^j$ coordinates with $D(f_n)\le n^{1-\varepsilon}$.
\end{thm}

\newpage
The second assertion follows by iteration, as observed by Kulkarni \cite{Ku}. The weak evasiveness conjecture in the same paper asks for a lower bound $D(f)=\Omega(n^{1-\delta})$ for each fixed $\delta>0$. Taking $\delta=\varepsilon/2$ in that conjecture gives a contradiction, since $D(f_n)/n^{1-\delta}\le n^{-\varepsilon/2}\to0$ along the powers of $m$. The construction uses a very large number of coordinates and does not settle the conjecture for graph properties.

Kahn, Saks and Sturtevant \cite{KSS} translated the monotone case into topology. If $f$ is nonconstant and monotone increasing, then the inputs with $f=0$, seen as sets of coordinates, form a simplicial complex. If $f$ is also weakly symmetric, then this complex is vertex-homogeneous, which means that its automorphisms act transitively on the vertices. They showed that the complex of a non-evasive function is collapsible, and therefore contractible, and used this to prove the conjecture for graph properties when the number of vertices is a prime power. In this language the conjecture for weakly symmetric functions says that every non-evasive vertex-homogeneous simplicial complex is a simplex. It was already known that contractibility alone is not enough for this conclusion. Oliver found a $\Z$-acyclic vertex-homogeneous complex that is not a simplex \cite{KSS}. Lutz \cite{Lu} gave further examples, including contractible ones. Lutz \cite{Lu}, citing \cite{KSS}, also attributes a construction of collapsible examples to Oliver. Joswig and Lutz \cite[Remark 4.18]{JL} later list their existence as an open question. Lemma~\ref{seed} below gives an example with a complete proof. On the other hand, Barmak and Minian \cite{BM} proved that the conclusion does hold for strongly collapsible complexes, which form a subclass of the non-evasive ones. The counterexample announced in \cite{Be} is also stated in this language, and it is described there as a complex of very high dimension.

\paragraph{Idea of the proof.}
The proof has two parts. The first part (Sections \ref{sec:cuts} and \ref{sec:seed}) produces a collapsible vertex-homogeneous complex $K$ that is not a simplex. The construction starts with Lutz's triangulation on 11 points with 30 triangles and a certificate of 475 elementary moves. Alexander duality and substitution yield a transitive symmetry group.

The second part (Sections \ref{sec:cover} and \ref{sec:tree}) is the main step and turns $K$ into a non-evasive function. When a complex is collapsed, its faces are removed in pairs, and the two faces of a pair differ in a single vertex. Knowing which pair contains the input would allow the tree to skip that vertex. The difficulty is to identify it before querying it. To get around this, we use three blocks of bits. Each block describes a face, and every vertex is represented by a whole row of bits, so that the vertex belongs to the face as soon as one bit in its row is~1. In addition, each bit that is 1 imposes a condition on the face described by another block. These conditions are ordered in the same way as the pairs of $K$. If the bits of the first block are read in decreasing order of their conditions, then the first bit that is 1 tells what to look for in the second block, and in every case there remains one bit whose value does not matter.

Section \ref{sec:final} completes the proof of Theorem~\ref{main}, describes the verification in Lean and contains some concluding remarks.

\sect{Cut decompositions}\label{sec:cuts}
All ground sets are finite. An input is identified with the set of coordinates where it is 1. A family of subsets of a ground set $U$ is called a \emph{lower family} if it contains every subset of each of its members. A lower family is thus the same as a simplicial complex, except that the empty family is also allowed. It is called \emph{proper} if it contains the empty set but not the full set $U$, and \emph{transitive} if some group of permutations of $U$ preserves the family and acts transitively on $U$. If $F$ is a proper lower family, then the function that is 0 on $F$ and 1 outside $F$ is increasing and not constant. A decision tree that decides membership in $F$ becomes a decision tree for this function if the two values at the leaves are exchanged, and this does not change its depth. The rest of the paper therefore deals with lower families.

The following notion describes how a family can be taken apart into pairs of sets that differ in one coordinate. Here \emph{toggling} a coordinate $i$ means adding $i$ to a set that does not contain it and removing it from a set that does. Define the families $F\subseteq 2^U$ that admit a \emph{cut decomposition} inductively by the following three rules.
\begin{enumerate}
\item The family $F$ is empty.
\item There is a coordinate $i\in U$ such that toggling $i$ preserves membership in $F$. Then $i$ is called \emph{free} on $F$.
\item There is a lower family $D$ such that both $F\cap D$ and $F\setminus D$ admit cut decompositions. Then $F$ is said to be cut by $D$.
\end{enumerate}
A cut decomposition is therefore a finite binary tree of cuts, and the pieces at its leaves are of the first two kinds. The pieces do not have to be lower families themselves. A family $F$ can also be cut according to the values of a monotone map $\pi:2^U\to2^E$. If each of the parts of $F$ on which $\pi$ is constant admits a cut decomposition, then so does $F$: cut by the elements $e\in E$ one at a time, which is possible because the sets $x$ with $e\notin\pi(x)$ form a lower family.

A nonempty lower family admits a cut decomposition exactly when it is collapsible as a simplicial complex. If the complex collapses to a point, then all its faces can be removed in pairs $S,S\cup\{i\}$, where the last pair consists of the empty face and the remaining vertex. What remains after each step is a lower family, and these families can be used for the cuts. For the converse, go through the pieces of a cut decomposition with the lower branch first at each cut. The union of the first few pieces is always a lower family, so the pairs in the last piece can be removed by elementary collapses, beginning with the largest sets. We do not use this fact in the proof, but it explains how the terminology is related to the literature.

The Alexander dual of a family $P\subseteq2^U$ is $P^*=\{x:U\setminus x\notin P\}$. If $B$ is a set disjoint from $U$, then $G_BP$ denotes the family with the same members as $P$ on the larger ground set $U\sqcup B$, so that the coordinates in $B$ are always absent. The family $P$ is called \emph{simple} if a finite sequence of duals, extensions $G_B$ and bijective renamings of the ground set leads from $P$ to a family that admits a cut decomposition; the sequence may be empty. This is the predicate \texttt{Simple} in the Lean file. A simple family does not have to be collapsible, and this will be important in Section~\ref{sec:seed}. The next lemma shows in particular that simplicity is not affected by the elementary expansions and collapses of Whitehead \cite{Wh}, which add or remove one pair of faces.

\begin{lem}\label{transfer}
If $P\subseteq Q$ are lower and $Q\setminus P$ admits a cut decomposition, then $P$ is simple exactly when $Q$ is simple.
\end{lem}
\begin{proof}
The assumption is preserved when the same operation is applied to both families. For an extension the same cuts and the same free coordinates still work, and for a renaming there is nothing to prove. Taking duals reverses the inclusion, so that $Q^*\subseteq P^*$, and the difference $P^*\setminus Q^*$ consists of the complements of the sets in $Q\setminus P$. When complements are taken everywhere, a cut by $D$ becomes a cut by $D^*$ with the two branches exchanged, and free coordinates remain free. Hence $P^*\setminus Q^*$ admits a cut decomposition as well.

Now suppose that one of $P$ and $Q$ is simple, and apply the operations that show this to both families. The result is two lower families $L\subseteq M$ such that $M\setminus L$ admits a cut decomposition, and one of $L$ and $M$ admits a cut decomposition too. If this is $L$, then cutting $M$ by $L$ gives a cut decomposition of $M$.

If it is $M$, then one more step is needed to exchange the roles of the two families. Let $b$ be a new coordinate. In terms of inputs $(x,b)$,
\[
 (G_{\{b\}}M)^*=\{(x,b):x\in M^*\ \lor\ b=0\}.
\]
Cut this family by the condition $x\in M^*$. Where the condition holds, $b$ is free. In the other part $b=0$ and $U\setminus x\in M$, so this part inherits a cut decomposition from $M$ by taking complements. Thus $(G_{\{b\}}M)^*$ admits a cut decomposition. It is contained in $(G_{\{b\}}L)^*$, and the difference of the two also admits one by the first part of the proof. Cutting the larger family by the smaller one gives a cut decomposition of $(G_{\{b\}}L)^*$. In either case both $P$ and $Q$ are simple.
\end{proof}

The operations in the definition of a simple family do not preserve transitivity, since an extension adds coordinates that are never used. The next lemma shows that the symmetry can be recovered by a substitution.

\begin{lem}\label{sub}
If a proper transitive lower family is simple, then some proper transitive lower family admits a cut decomposition.
\end{lem}
\begin{proof}
Follow the operations that show that the given family is simple, and at each step let $P$ be the current family on the ground set $U$. Together with $P$ keep a finite set $W$ and a monotone map $q:2^W\to2^U$ such that the family $R=\{x\subseteq W:q(x)\in P\}$ is proper, lower and transitive on $W$. It is also required that every $i\in U$ has a private coordinate in $W$; this means that toggling this coordinate of $x$ can change $q(x)$ in the element $i$ only.

At the start take $W=U$ and let $q$ be the identity. A renaming of $U$ only renames the elements of $q(x)$. For the dual, replace $q(x)$ by $U\setminus q(W\setminus x)$; this is again a monotone map, it realizes the family $R^*$, and the private coordinates stay the same.

For an extension $G_B$ take independent copies of $W$ indexed by $\{0\}\sqcup B$, and let $x_0$ and $x_b$, $b\in B$, be the parts of an input $x$ in these copies. The elements of $U$ are determined by $q(x_0)$ as before, and an element $b\in B$ is present exactly when $x_b\notin R$. The new map is monotone because $R$ is lower. The new input belongs to the new family exactly when all the parts $x_0$ and $x_b$ belong to $R$. This condition is preserved by permutations of the copies and by the action of the given group within each of them, so the new family is transitive; it is also proper and lower. For $b\in B$ any coordinate in the copy with index $b$ can serve as the private coordinate, and there is at least one because $W$ is not empty.

At the end $P$ admits a cut decomposition. Since $q$ is monotone, every cut by a lower family $D$ gives a cut of $R$ by the lower family of all $x$ with $q(x)\in D$. If $i$ is free on a piece, then the private coordinate of $i$ is free on the corresponding piece of $R$. So $R$ admits a cut decomposition, and it is a proper transitive lower family.
\end{proof}

\sect{The starting family}\label{sec:seed}
The starting point is the identified dodecahedron. If the opposite faces of a solid dodecahedron are glued together after a turn by $\pi/5$, the result is the Poincar\'e homology sphere. The identified dodecahedron is the image of the surface of the dodecahedron, that is, the 2-skeleton of the Poincar\'e homology sphere. It has five vertices, ten edges and six pentagons, and the alternating group $A_5$ acts on it without a fixed point. This action goes back to Floyd and Richardson \cite{FR}. We use the triangulation of this complex with thirty triangles in Lutz \cite[Section 4]{Lu}, whose points are $0,\ldots,10$. The points $0,\ldots,4$ and the ten edges between them are the vertices and edges of the identified dodecahedron, and each of the points $5,\ldots,10$ is the centre of one of the six pentagons. Each centre is joined to the five edges of its pentagon. These are listed in the following table, where $ij$ stands for the edge $\{i,j\}$.
\[
\begin{array}{c|ccccc@{\qquad}c|ccccc}
5&01&02&13&24&34&6&01&03&14&23&24\\
7&01&04&12&23&34&8&02&03&12&14&34\\
9&02&04&13&14&23&10&03&04&12&13&24
\end{array}
\]
Let $T$ be the set of these thirty triangles and $N$ the simplicial complex they generate. Let $X$ be the family of all subsets of $T$ whose triangles have a common point, together with the empty set. Thus $X$ is the nerve of the cover of $N$ by its thirty maximal triangles. It has one vertex for each of the thirty triangles, and it is the complex called $K_1$ in \cite{Lu}. By the nerve theorem, see \cite[Theorem 4.3]{Bar}, $X$ is homotopy equivalent to $N$, which is $\Z$-acyclic but not contractible \cite{Lu}. The function that belongs to $X$ is therefore evasive by \cite{KSS}, and $X$ cannot be used directly. Instead we show that $X$ is simple; Lemma~\ref{sub} then gives a different transitive family, and this one does admit a cut decomposition.

The lower family $X$ is proper, because no point lies in all thirty triangles. It is also transitive. The Lean file contains two tables that give, for each triangle $t$, a permutation of the points and a permutation of the triangles that carry the first triangle to $t$. It is checked that these maps are injective and preserve the incidence of points and triangles, so the automorphisms of $X$ act transitively on $T$.

\paragraph{The certificate.}
Let $\Sigma N$ be the suspension of $N$ with two new points 11 and 12. Its faces are the faces of $N$, either alone or together with one of the two new points. There are 246 of them if the empty face is included. Since $N$ is connected and $\Z$-acyclic, its suspension is contractible, and it follows from simple homotopy theory \cite{Coh} that $\Sigma N$ can be reduced to a point by elementary expansions and collapses. The certificate is an explicit list of such moves. All moves use only the points $0,\ldots,12$. A final deletion removes the remaining vertex together with the empty face, leaving the empty family.

The list is called \texttt{traceData} in the Lean file and contains 475 pairs $(a,i)$. Here $a=\sum_{j\in S}2^j$ encodes a set $S\subseteq\{0,\ldots,12\}$, and the pair stands for the move that toggles the membership of the two sets $S$ and $S\cup\{i\}$ in the current family. The moves are checked one at a time. It is required that $i<13$ and $i\notin S$. If the two sets are added, then the new family must contain the old family and all subsets of $S\cup\{i\}$. If they are removed, then the new family must be contained in the old family and must not contain any set that includes $S$. Thus every intermediate family is lower. There are 176 additions and 299 removals, and the last move removes $\varnothing$ and $\{5\}$. The difference between two consecutive families is a pair $S,S\cup\{i\}$, which admits a cut decomposition because $i$ is free on it. In the Lean file a whole family is also stored as one integer, called a word, in which bit number $a$ is 1 exactly when the set encoded by $a$ belongs to the family. The first word describes the union of the power sets of the sixty tetrahedra that arise by adding 11 or 12 to each of the thirty triangles.

\begin{lem}\label{seed}
There is a finite proper transitive lower family $K$ with a cut decomposition.
\end{lem}

In topological terms, $K$ is a collapsible vertex-homogeneous complex that is not a simplex. The proof uses the certificate above.

\begin{proof}
The empty family admits a cut decomposition. Going backwards through the list of moves and applying Lemma~\ref{transfer} at each step shows that $\Sigma N$ is simple. This remains true if the ground set contains additional coordinates that are never used, since the same pairs still work. With the thirty triangles as additional coordinates, it follows that the suspension of the family $P=G_TN$ is simple.

The next step is to show that $P$ itself is simple. Write $\delta Q=(G_{\{b\}}Q)^*$ for a family $Q$, where $b$ is a new coordinate each time. If $b$ and $c$ are the new coordinates in $\delta\delta P$, then membership of $(x,b,c)$ in this family means
\[
 c=0\quad\lor\quad (b=0\text{ and }x\in P).
\]
So $\delta\delta P$ contains the suspension of $P$ with the new points $b$ and $c$. The sets in the difference are those with $c=0$ and $x\notin P$, and $b$ is free on them. Lemma~\ref{transfer} shows that $\delta\delta P$ is simple. Since it is obtained from $P$ by extensions and duals, $P$ is simple by definition.

It remains to pass from $N$ to its nerve $X$. Pairs $(S,F)$ of a set $S$ of points and a set $F$ of triangles are regarded as subsets of the disjoint union of both ground sets. Let $Y$ be the family of all such pairs with $S\in N$ and $F\in X$ for which every point of $S$ lies in every triangle of $F$. This is a lower family, and its members with $F=\varnothing$ form the family $P$. Consider the members with a fixed $F\ne\varnothing$. Here $S$ can be any subset of the common intersection of the triangles in $F$; this intersection is not empty, and each of its points is free. Since the map $(S,F)\mapsto F$ is monotone, cutting $Y\setminus P$ according to $F$ gives a cut decomposition. Hence $Y$ is simple by Lemma~\ref{transfer}.

The members of $Y$ with $S=\varnothing$ form a copy of $X$, extended by the points as unused coordinates. For a fixed $S\ne\varnothing$ in $N$, the set $F$ can be any subset of the set of triangles that contain $S$; this set is not empty, and each of its triangles is free. As before, cut the difference according to $S$ and apply Lemma~\ref{transfer}. It follows that the extended copy of $X$ is simple, and hence $X$ is simple. Lemma~\ref{sub} applied to $X$ gives the family $K$.
\end{proof}

The last two steps of the proof are a combinatorial form of Dowker's theorem \cite{Dow} on the two complexes that belong to a relation, here the incidence relation between points and triangles. A version of this theorem for simple homotopy types was proved by Barmak \cite[Theorem 4.4]{Bar}.

\sect{The ordered cover}\label{sec:cover}
Let $K$ be the family from Lemma~\ref{seed}, on the ground set $U$, and fix a cut decomposition of $K$. Go through the pieces at its leaves, visiting the lower branch first at each cut, number the nonempty pieces $0,1,2,\ldots$ in this order, and fix a free coordinate for each of them. For $x\in K$ let $d(x)$ be the number of the piece that contains $x$, and let $p(x)$ be the free coordinate chosen for this piece. Set
\[
 r(x)=(|U|+1)d(x)+|x\setminus\{p(x)\}|.
\]
Here $p(x)$ is called the \emph{pivot} and $r(x)$ the \emph{rank} of $x$.

Toggling $p(x)$ in $x$ gives another member of the same piece, which has the same pivot and the same rank. The members of $K$ are therefore divided into pairs; the set in a pair that contains the pivot is called the \emph{upper member} of the pair. If $x\subseteq y$ in $K$, then $d(x)\le d(y)$, because at the first cut that separates $x$ from $y$ the smaller set must lie in the lower branch. Consequently $r(x)\le r(y)$, and equality holds only if $x$ and $y$ have the same pivot and agree away from it. A pairing with such a rank function is an acyclic matching in the sense of discrete Morse theory, which was applied to evasiveness by Forman \cite{For}.

Let $w=p(\varnothing)$. Then $\{w\}\in K$, and by transitivity $K$ contains every singleton.

Let $J$ be the set of all upper members, that is, of all $a\in K$ with $p(a)\in a$. Add one more index $*$ and put $I=\{*\}\sqcup J$. The elements of $I$ will play two roles, first as positions and then as labels. Take one copy of $K$ for each position; more precisely, let $V=I\times U$, and let $P$ be the family of all $Y\subseteq V$ such that each section $Y_j=\{u:(j,u)\in Y\}$, $j\in I$, belongs to $K$. This is again a proper transitive lower family, since the positions can be permuted and a separate automorphism of $K$ can be applied in each of them.

There is one subfamily $L_i$ of $P$ for each $i\in I$, and all of them are translates of $L_*$. Let $D_*=\{w\}$ and $D_a=a$ for $a\in J$, and define
\[
 L_*=\{Y\in P:\exists j\in I,\ Y_j\subseteq D_j\}.
\]
Thus a set $Y\in P$ belongs to $L_*$ if at least one of its sections is contained in the set that is prescribed for its position. For $a\in J$ the family $L_a$ is defined in the same way, except that the sets prescribed at the positions $*$ and $a$ are now $a$ and $\{p(a)\}$, respectively. It can also be obtained from $L_*$ by exchanging the positions $*$ and $a$ and then applying in position $a$ an automorphism of $K$ that moves $w$ to $p(a)$. Hence, if $H=\AG(P)$ denotes the automorphism group of $P$, there are $g_i\in H$ with $L_i=g_iL_*$ for all $i\in I$.

We need two properties of these families. First, every $L_i$ contains the set $\{v_*\}$, where $v_*=(*,w)$. Indeed $\{v_*\}\in P$ since $\{w\}\in K$, and the section of $\{v_*\}$ at every position in $J$ is empty. Second, the families $L_i$ cover $P$. To see this, let $Y\in P$ and $x=Y_*$. Then $x$ is contained in the upper member $a=x\cup\{p(x)\}$ of its pair, and so $Y\in L_a$.

Finally, each label gets a weight, namely $q(*)=0$ and $q(a)=1+r(a)$ for $a\in J$; several labels may have the same weight. Define
\[
 R_i=L_i\setminus\bigcup_{q(j)<q(i)}L_j,
\]
so that $R_i$ consists of the members of $L_i$ that do not lie in any $L_j$ of smaller weight. The following lemma says that one coordinate of a set in $R_i$ can be left unread as long as only the families $L_j$ up to the weight of $i$ matter.

\begin{lem}\label{spare}
For each $i\in I$ there is a nonempty set $E_i\subseteq V$ with the following property. If $Y\subseteq V$ is known outside $E_i$, then one can select $b\in E_i$ such that, for every completion $Y\in R_i$ of the known part, toggling $b$ preserves the answers to all the tests $Y\in L_j$ with $q(j)\le q(i)$. In particular the toggle preserves $R_i$.
\end{lem}
\begin{proof}
Consider first $i=*$. Here $R_*=L_*$, and $L_*$ is the only test that has to be preserved. Let $E_*$ consist of one point in each position, namely $w$ in position $*$ and $p(a)$ in position $a$ for $a\in J$. The selected point in position $j$ belongs to $D_j$. Hence the bits outside $E_*$ determine whether $Y_j\subseteq D_j$ for every $j$. If it holds for some $j$, choose $b$ in such a position. After toggling $b$ the inclusion $Y_j\subseteq D_j$ still holds, and the section $Y_j$ stays in $K$ because $D_j\in K$. If it holds for no $j$, then there is no completion in $R_*$, and $b$ can be any point of $E_*$.

Now let $i=a\in J$. Here $E_a$ consists of the single point $b=(*,p(a))$. Suppose that $Y\in R_a$. Since $q(*)<q(a)$, this implies $Y\notin L_*$, and therefore $Y_j\not\subseteq j$ for every $j\in J$. These sections do not change when $b$ is toggled. Since $\{p(j)\}\subseteq j$ for $j\in J$, it follows that, for sets in $P$ with these sections, membership in $L_j$ with $j\in J$ only depends on the section $x=Y_*$ in position $*$ and holds exactly when $x\subseteq j$. In particular $x\subseteq a$, so $r(x)\le r(a)$. On the other hand, $x$ is contained in the upper member of its own pair. This upper member is a label of weight $1+r(x)$, and $Y$ lies in the family $L_j$ that belongs to it. Since $Y$ does not lie in any $L_j$ of weight smaller than $q(a)=1+r(a)$, it follows that $r(x)=r(a)$ and hence $p(x)=p(a)$. So toggling $b$ exchanges the two members of the pair of $x$. It preserves membership in $K$ and the rank of $x$.

Let $j\in J$ be a label with $q(j)\le q(a)$. If one of the two sets in the pair of $x$ is contained in $j$, then its rank is at most $r(j)\le r(a)$. All three ranks must then be equal, so that $p(j)=p(a)$. Since $p(j)\in j$, the other set of the pair is contained in $j$ as well. The answer to the test $Y\in L_j$ is therefore the same for both values of $b$. It remains to consider the test $L_*$, which now only asks whether $x\subseteq\{w\}$. If this holds for one of the two sets in the pair, then this set belongs to the pair of the empty set, whose pivot is $w$, and it holds for the other set as well. Thus $Y$ stays outside $L_*$ after the toggle.
\end{proof}

\sect{Three blocks and the decision tree}\label{sec:tree}
Divide the input into three blocks $A,B,C$. For every ordered pair of distinct blocks $s,t$ there is one bit for each tuple
\[
 (s,v,t,i,g),\qquad s\ne t,\quad v\in V,\quad i\in I,\quad g\in H .
\]
The bits with given $s$ and $v$ form the row $v$ of block $s$, and $t$ is called the target of the bit. A row is present if at least one of its bits is 1, and $S_s\subseteq V$ denotes the set of rows that are present in block $s$. The input is accepted precisely when
\begin{equation}\label{accept}
 S_s\in P\ \text{for all }s,\qquad g^{-1}S_t\in L_*\ \text{for each bit }(s,v,t,i,g)\text{ that is 1}.
\end{equation}
A bit set to 1 makes its row present in block $s$ and requires $S_t$ to lie in $gL_*$. The tag $i$ distinguishes the bits selected below even when two automorphisms $g_i$ coincide.

The accepted inputs form a lower family, since changing a bit from 1 to 0 can only make the sets $S_s$ smaller and remove conditions. The empty input is accepted and the full input is not. The family is also transitive. The blocks can be permuted, and independently of this the tags can be permuted. For $h_A,h_B,h_C\in H$ another symmetry sends $(s,v,t,i,g)$ to $(s,h_s v,t,i,h_t g)$. Since $s\ne t$, the elements $h_s$ and $h_t$ can be chosen independently of each other, so $v$ and $g$ can be moved to any other row and any other group element. Together these symmetries act transitively on the bits. The number of coordinates is
\[
 m=6|V|\,|I|\,|H|>1.
\]

\begin{lem}\label{tree}
Membership in \eqref{accept} has a decision tree of depth at most $m-1$.
\end{lem}
\begin{proof}
In each row single out the bits $(s,v,t,i,g_i)$, one for each $i\in I$, where the target $t$ is given by the following table.
\[
\begin{array}{c|cccc}
\text{row}&(A,v),\ v\ne v_* &(A,v_*)&(B,v)&(C,v)\\ \hline
\text{target}&B&C&C&A
\end{array}
\]
These are the retained bits. If a retained bit with tag $i$ is 1, then its condition says that $S_t\in L_i$; the weight of the bit is the weight of $i$. Whenever several choices are possible below, one of them is fixed in advance. It is enough to show that every input is either rejected before all bits are read or leads to an unread bit that is immaterial, in the sense that its value cannot affect the answer. In the second case read all the other bits and evaluate as if this bit were 0.

\paragraph{Outside the retained bits.}
First read all the bits that are not retained. Suppose that one of them is 1. Then its row is present. Let $t$ be the target that the table gives for this row, and read all of block $t$. If $S_t\notin P$, reject. Otherwise $S_t$ lies in some $L_i$, because these families cover $P$. The retained bit with tag $i$ in the same row has not been read. It cannot change which rows are present, since its row is present anyway, and its own condition $S_t\in L_i$ is satisfied; so this bit is immaterial.

\paragraph{The first block.}
From now on all bits that are not retained are 0. Set the row $(A,v_*)$ aside and read the other rows of block $A$ in order of decreasing weight: first all bits of the largest weight in these rows, then all bits of the next smaller weight, and so on. Stop after the first weight at which some bit is 1.

If there is no such weight, then $S_A\subseteq\{v_*\}$. Since $\{v_*\}$ belongs to every $L_i$, this means that $S_A\in P$ and that every condition with target $A$ is satisfied. Read block $C$ and reject if $S_C\notin P$. Otherwise $S_C$ lies in some $L_i$. The retained bit with tag $i$ in the row $(A,v_*)$, which has target $C$, is then immaterial: it may change $S_A$, but all conditions with target $A$ still hold, and so does its own condition on $S_C$.

Now suppose that a bit was found to be 1, with tag $i$ in the row $(A,v)$. The input can only be accepted if $S_B\in L_i$. Every retained bit with target $B$ lies in one of these rows. Those of weight greater than $q(i)$ are all 0, so every condition on $S_B$ that can still occur has weight at most $q(i)$. The bits of smaller weight in the row $(A,v)$ have not been read, and neither have the row $(A,v_*)$ and the retained bits in the blocks $B$ and $C$.

\paragraph{The second block.}
Read all rows $(B,v)$ with $v\notin E_i$, where $E_i$ is the set in Lemma~\ref{spare}. Then $S_B$ is known outside $E_i$; select $b\in E_i$ as in the lemma, and read the rest of block $B$ except for the row $b$. There are now two possibilities for $S_B$, which differ in $b$. By the lemma either both belong to $R_i$ or neither does, so it is known whether $S_B\in R_i$.

If $S_B\notin R_i$, read the row $b$ as well. If it turns out that $S_B\notin L_i$, reject; the row $(A,v_*)$ has not been read. Otherwise there is a label $j$ with $q(j)<q(i)$ and $S_B\in L_j$. The retained bit with tag $j$ in the row $(A,v)$ has not been read, and it is immaterial: its row is present because of the bit with tag $i$, and its own condition is satisfied.

If $S_B\in R_i$, read block $C$ and reject if $S_C\notin P$. Otherwise $S_C$ lies in some $L_j$. Consider the retained bit with tag $j$ in the row $(B,b)$, which has target $C$. Its own condition is satisfied, and apart from this it can only change $S_B$ by the element $b$. Both possible sets $S_B$ lie in $R_i\subseteq P$, and by Lemma~\ref{spare} they give the same answers to all the conditions on $S_B$ that can occur. So this bit is immaterial, and at least one query is saved in every case.
\end{proof}

\sect{Proof of the theorem and verification}\label{sec:final}
\begin{proof}[Proof of Theorem~\ref{main}]
Let $K$ be the family from Lemma~\ref{seed}, and construct the condition \eqref{accept} from it as in Sections \ref{sec:cover} and \ref{sec:tree}. Let $f$ be the function that is 1 exactly when the input is rejected. As shown above, $f$ is increasing, not constant and weakly symmetric, and Lemma~\ref{tree} gives $D(f)\le m-1$.

The second statement follows by iteration, as in Kulkarni's observation \cite{Ku}. Let $f_m=f$, and let the next function be the composition of $f$ with the outputs of $m$ disjoint copies of the previous function. Composition preserves monotonicity and both constant-input values. The symmetry group of the outer function $f$ permutes the $m$ copies transitively. Within each copy the symmetry group of the previous function acts independently and transitively. Together these actions are transitive on all input coordinates. Replacing every query in the tree for $f$ by the tree for the corresponding copy gives a decision tree for the composition. Hence
\[
 D(f_{m^j})\le (m-1)^j=(m^j)^{1-\varepsilon},\qquad
 \varepsilon=1-\frac{\log(m-1)}{\log m}>0 .\qedhere
\]
\end{proof}

\paragraph{Verification in Lean.}
The file \texttt{TransitiveBoolean.lean} contains the proof of Theorem~\ref{main} and all the finite data. It uses Lean 4.19.0 \cite{dMU} and version 4.19.0 of the library mathlib \cite{mC}. The declaration \texttt{Words.checked} verifies the 475 moves, \texttt{Seed.initial\_spec} shows that the first word describes the suspension of $N$, and \texttt{Seed.incidence\_check} checks the tables of permutations. These finite computations are carried out by the kernel of Lean. The main results are \texttt{counterexample}, which is the first statement of Theorem~\ref{main}, and \texttt{theorem\_one}, which includes the bound for all powers $m^j$. All these names belong to the namespace \texttt{Evasiveness}.

The Lean proof of Lemma~\ref{tree} follows the text above but is organized as a proof by contradiction. Suppose that some of the bits have been read and that no decision tree saves a query from there on. Then this is still the case after the next query for at least one of its two answers, since otherwise the two trees that save a query could be joined to one. If no tree saves a query from the start, the answers can therefore be chosen one after the other so that no query is ever saved, and this contradicts the case distinction in the proof of Lemma~\ref{tree}.

\paragraph{Concluding remarks.}
Rivest and Vuillemin \cite{RV} exclude prime powers as values of $m$. The construction above gives a multiple of six. O'Donnell, Saks, Schramm and Servedio \cite[Theorem 2.1]{OSSS} proved that every nonconstant monotone weakly symmetric function on $n$ coordinates needs at least $n^{2/3}$ queries, even for randomized decision trees that make no errors, so $\varepsilon$ can be at most $1/3$. The least possible $m$ remains unknown. The results in the introduction give $m\ge15$.

\paragraph{Use of AI tools.}
The research, programs and draft were developed with AI assistance, including GPT-6.3 Astra. AI assistance was also used for the Lean formalization and this revision. The author is responsible for the content.

\paragraph{Data availability.}
The \href{https://zenodo.org/records/25618304}{accompanying archive} contains the Lean proof both as a single file and as the modular project \texttt{UP0693}. Each includes a replay program that checks the declarations in a fresh Lean environment. The README files give the commands.


\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{3.5pt}
\bibitem{ABM}
K. Adiprasito, B. Benedetti and G. Menara,
\emph{On the topological evasiveness conjecture},
in preparation, 2026, see
\url{https://www.math.miami.edu/~bruno/publications.html}.
\bibitem{Bar}
J.~A. Barmak,
\emph{On Quillen's Theorem A for posets},
J. Combin. Theory Ser. A \textbf{118} (2011), 2445--2453.
\href{https://doi.org/10.1016/j.jcta.2011.06.008}{doi:10.1016/j.jcta.2011.06.008}.
\bibitem{BM}
J.~A. Barmak and E.~G. Minian,
\emph{Strong homotopy types, nerves and collapses},
Discrete Comput. Geom. \textbf{47} (2012), 301--328.
\href{https://doi.org/10.1007/s00454-011-9357-5}{doi:10.1007/s00454-011-9357-5}.
\bibitem{Be}
B. Benedetti,
\emph{The topological evasiveness conjecture},
talks at the University of Miami, 27 April 2026 (\href{https://mathematics.miami.edu/events/seminars/index.html}{abstract}), and at Combinatorial Algebraic Topology and Applications IV, Pisa, 23 June 2026 (\href{https://indico.sns.it/event/134/contributions/1080/}{abstract}).
\bibitem{BMZ}
A. Bj\"orner, J. Matou\v{s}ek and G.~M. Ziegler,
\emph{Using Brouwer's fixed point theorem},
in: A Journey Through Discrete Mathematics, Springer, Cham, 2017, 221--271.
\href{https://doi.org/10.1007/978-3-319-44479-6_10}{doi:10.1007/978-3-319-44479-6\_10}.
\bibitem{Coh}
M.~M. Cohen,
\emph{A Course in Simple-Homotopy Theory},
Graduate Texts in Mathematics 10, Springer, New York, 1973.
\href{https://doi.org/10.1007/978-1-4684-9372-6}{doi:10.1007/978-1-4684-9372-6}.
\bibitem{Dow}
C.~H. Dowker,
\emph{Homology groups of relations},
Ann. of Math. \textbf{56} (1952), 84--95.
\href{https://doi.org/10.2307/1969768}{doi:10.2307/\allowbreak1969768}.
\bibitem{FR}
E.~E. Floyd and R.~W. Richardson,
\emph{An action of a finite group on an $n$-cell without stationary points},
Bull. Amer. Math. Soc. \textbf{65} (1959), 73--76.
\href{https://doi.org/10.1090/S0002-9904-1959-10282-2}{doi:10.1090/S0002-9904-1959-10282-2}.
\bibitem{For}
R. Forman,
\emph{Morse theory and evasiveness},
Combinatorica \textbf{20} (2000), 489--504.
\href{https://doi.org/10.1007/s004930070003}{doi:10.1007/\allowbreak s004930070003}.
\bibitem{GDHJ}
S.-X. Gao, D.-Z. Du, X.-D. Hun and X. Jia,
\emph{Rivest--Vuillemin conjecture is true for monotone Boolean functions with twelve variables},
Discrete Math. \textbf{253} (2002), 19--34.
\href{https://doi.org/10.1016/S0012-365X(01)00446-0}{doi:10.1016/S0012-365X(01)00446-0}.
\bibitem{GHW}
S.-X. Gao, X.-D. Hu and W. Wu,
\emph{Nontrivial monotone weakly symmetric Boolean functions with six variables are elusive},
Theoret. Comput. Sci. \textbf{223} (1999), 193--197.
\href{https://doi.org/10.1016/S0304-3975(98)00350-8}{doi:10.1016/S0304-3975(98)00350-8}.
\bibitem{GWDH}
S.-X. Gao, W. Wu, D.-Z. Du and X.-D. Hu,
\emph{The Rivest--Vuillemin conjecture on monotone Boolean functions is true for ten variables},
J. Complexity \textbf{15} (1999), 526--536.
\href{https://doi.org/10.1006/jcom.1999.0521}{doi:10.1006/jcom.1999.0521}.
\bibitem{Ill}
N. Illies,
\emph{A counterexample to the generalized Aanderaa--Rosenberg conjecture},
Inform. Process. Lett. \textbf{7} (1978), 154--155.
\href{https://doi.org/10.1016/0020-0190(78)90081-9}{doi:10.1016/0020-0190(78)90081-9}.
\bibitem{JL}
M. Joswig and F.~H. Lutz,
\emph{One-point suspensions and wreath products of polytopes and spheres},
J. Combin. Theory Ser. A \textbf{110} (2005), 193--216.
\href{https://doi.org/10.1016/j.jcta.2004.09.009}{doi:10.1016/j.jcta.2004.09.009},
\href{https://arxiv.org/abs/math/0403494}{arXiv:math/0403494}.
\bibitem{KSS}
J. Kahn, M. Saks and D. Sturtevant,
\emph{A topological approach to evasiveness},
Combinatorica \textbf{4} (1984), 297--306.
\href{https://doi.org/10.1007/BF02579140}{doi:10.1007/BF02579140}.
\bibitem{Ku}
R. Kulkarni,
\emph{Evasiveness through a circuit lens},
Proc. 4th Conf. Innovations Theoret. Comput. Sci. (ITCS 2013), ACM, 2013, 139--144.
\href{https://doi.org/10.1145/2422436.2422454}{doi:10.1145/2422436.2422454}.
\bibitem{LY}
L. Lov\'asz and N. Young,
\emph{Lecture notes on evasiveness of graph properties},
2002.
\href{https://arxiv.org/abs/cs/0205031}{arXiv:cs/0205031}.
\bibitem{Lu1}
F.~H. Lutz,
\emph{Some results related to the evasiveness conjecture},
J. Combin. Theory Ser. B \textbf{81} (2001), 110--124.
\href{https://doi.org/10.1006/jctb.2000.2000}{doi:10.1006/jctb.2000.2000}.
\bibitem{Lu}
F.~H. Lutz,
\emph{Examples of $\Z$-acyclic and contractible vertex-homogeneous simplicial complexes},
Discrete Comput. Geom. \textbf{27} (2002), 137--154.
\href{https://doi.org/10.1007/s00454-001-0057-4}{doi:10.1007/s00454-001-0057-4}.
\bibitem{mC}
The mathlib Community,
\emph{The Lean mathematical library},
Proc. 9th ACM SIGPLAN Int. Conf. Certified Programs and Proofs (CPP 2020), ACM, 2020, 367--381.
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/\allowbreak3372885.3373824}.
\bibitem{dMU}
L. de Moura and S. Ullrich,
\emph{The Lean 4 theorem prover and programming language},
in: Automated Deduction -- CADE 28, Lecture Notes in Comput. Sci. 12699, Springer, 2021, 625--635.
\href{https://doi.org/10.1007/978-3-030-79876-5_37}{doi:10.1007/978-3-030-79876-5\_37}.
\bibitem{OSSS}
R. O'Donnell, M. Saks, O. Schramm and R.~A. Servedio,
\emph{Every decision tree has an influential variable},
Proc. 46th IEEE Symp. Foundations of Computer Science (FOCS 2005), 31--39.
\href{https://doi.org/10.1109/SFCS.2005.34}{doi:10.1109/SFCS.2005.34}.
\bibitem{RV}
R.~L. Rivest and J. Vuillemin,
\emph{On recognizing graph properties from adjacency matrices},
Theoret. Comput. Sci. \textbf{3} (1976), 371--384.
\href{https://doi.org/10.1016/0304-3975(76)90053-0}{doi:10.1016/0304-3975(76)90053-0}.
\bibitem{Ros}
A.~L. Rosenberg,
\emph{On the time required to recognize properties of graphs: a problem},
SIGACT News \textbf{5} (1973), 15--16.
\href{https://doi.org/10.1145/1008299.1008302}{doi:10.1145/1008299.1008302}.
\bibitem{TWD}
G. Tong, W. Wu and D.-Z. Du,
\emph{On Rivest--Vuillemin conjecture for fourteen variables},
preprint, 2017.
\href{https://arxiv.org/abs/1701.02374}{arXiv:1701.02374}.
\bibitem{Wh}
J.~H.~C. Whitehead,
\emph{Simplicial spaces, nuclei and $m$-groups},
Proc. London Math. Soc. (2) \textbf{45} (1939), 243--327.
\href{https://doi.org/10.1112/plms/s2-45.1.243}{doi:10.1112/plms/s2-45.1.243}.
\end{thebibliography}
\endgroup
\end{document}